\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{regular-colouring-defect}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{regular-colouring-defect}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Problem,numbered=no]{problemnn}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{regular-colouring-defect}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{regular-colouring-defect}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{regular-colouring-defect}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{regular-colouring-defect}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@FR94\endcsname{%
  Genghua Fan and Andr\'e Raspaud.
  \href{https://doi.org/10.1006/jctb.1994.1039}{\emph{Fulkerson's conjecture and circuit covers}}.
  J.~Combin. Theory Ser.~B \textbf{61}(1) (1994), 133--138.}
\expandafter\def\csname paper@KMNS22\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.disc.2022.113040}{\emph{Girth, oddness, and colouring defect of snarks}}.
  Discrete Math. \textbf{345}(11) (2022), 113040.}
\expandafter\def\csname paper@KMNS26\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.26493/1855-3974.3291.a20}{\emph{Regular colouring defect of a cubic graph and the conjectures of Fan--Raspaud and Fulkerson}}.
  Ars Math. Contemp. \textbf{26}(2) (2026), P2.02.}
\expandafter\def\csname paper@Ste15\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.21798}{\emph{1-factor and cycle covers of cubic graphs}}.
  J.~Graph Theory \textbf{78}(3) (2015), 195--206.}
\expandafter\def\csname paper@U26\endcsname{%
  Nikolay Ulyanov + AI-Slop.
  \href{https://hexagonmath.org/2612.04264}{\emph{Graph Puzzles IV.4-preview: Hypohamiltonian permutation snarks of colouring defects 4 and 5}}.
  Hexagon preprint 2612.04264 (2026).}

\title[Graph Puzzles IV.6-preview: Unbounded regular colouring defect]{Graph Puzzles IV.6-preview: Unbounded regular colouring defect at colouring defect six}
\author{Nikolay Ulyanov + AI-Slop}
\date{26 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.6-preview: Unbounded regular colouring defect at colouring defect six},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\DeclareMathOperator{\df}{df}
\DeclareMathOperator{\rdf}{rdf}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera asked whether
the colouring defect and the regular colouring defect can be
arbitrarily far apart on cyclically $4$-edge-connected snarks of girth
at least~$5$. We show that they can. The colouring defect of a cubic
graph is the least number of edges left uncovered by three perfect
matchings, and the regular colouring defect is the least such number
when no edge may lie in all three matchings. For every positive
integer $k$, and for $c=4$ as well as for $c=5$, we construct a snark
of girth~$5$, cyclic edge-connectivity~$c$ and oddness~$2$ whose
colouring defect is $6$ and whose regular colouring defect is at
least $k+6$. By a theorem of Steffen the two invariants agree on every
simple triangle-free bridgeless cubic graph of colouring defect at
most~$5$, so $6$ is the least colouring defect at which they can
differ on such snarks. Each of our snarks is assembled from two
pentagons and four copies of a multipole taken from a snark of large girth.
Three suitable perfect matchings leave only six edges uncovered, all
of them in the pentagons. Three perfect matchings without a common
edge leave uncovered every second edge of some even circuit, and all
even circuits of our snarks are long. Our snarks are
neither critical nor hypohamiltonian, and they are not permutation
snarks. In those classes the two defects are conjectured to agree
for cyclically $4$-edge-connected snarks of girth at least~$5$.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and
\v{S}koviera~\bothcite{KMNS26} asked whether the colouring defect and
the regular colouring defect of a snark can be arbitrarily far apart
when the snark is cyclically $4$-edge-connected and has girth at
least~$5$. We answer the question in the affirmative
(\Cref{thm:main}). The difference is unbounded already among snarks
of colouring defect~$6$, the least value at which the two invariants
can differ on such snarks, and it stays unbounded among cyclically
$5$-edge-connected snarks.

All graphs are finite. A \emph{circuit} is a connected $2$-regular
graph, and the \emph{girth} of a graph is the length of a shortest
circuit in it. A \emph{$3$-edge-colouring} of a graph assigns one of
three colours to every edge so that edges with a common vertex
receive distinct colours. A \emph{snark} is a connected
bridgeless cubic graph without a $3$-edge-colouring. For a set $U$ of
vertices of a graph $G$ we write $\delta_G(U)$ for the set of edges
with exactly one end in~$U$. If $U$ and its complement are nonempty,
then $\delta_G(U)$ is an \emph{edge cut} with \emph{shores} $U$ and
$V(G)\setminus U$, and the cut is \emph{cyclic} if each shore induces
a subgraph that contains a circuit. A connected graph is
\emph{cyclically $k$-edge-connected} if it has no cyclic edge cut
with fewer than $k$ edges. The \emph{cyclic edge-connectivity} of a
graph with a cyclic edge cut is the least number of edges in such a
cut. Snarks that are cyclically $4$-edge-connected and have girth at
least $5$ are often called nontrivial.

Let $G$ be a bridgeless cubic graph. A \emph{$3$-array} of $G$ is a
triple
$(M_1,M_2,M_3)$ of perfect matchings of~$G$, in which repetitions are
allowed. An edge is \emph{uncovered}, \emph{simply covered},
\emph{doubly covered} or \emph{triply covered} by the array if it
lies in none, one, two or all three of the matchings. The
\emph{colouring defect} $\df(G)$ is the least number of uncovered
edges of a $3$-array of~$G$. This invariant was introduced by
Steffen~\bothcite{Ste15} under the name $\mu_3(G)$. The graph $G$ has
colouring defect $0$ exactly when it has a $3$-edge-colouring, and
every snark has colouring defect at least~$3$
\citep[Corollary~2.5]{Ste15}.

A $3$-array is \emph{regular} if it has no triply covered edge, that
is, if $M_1\cap M_2\cap M_3=\varnothing$. Fan and
Raspaud~\bothcite{FR94} conjectured that every bridgeless cubic graph
has a regular $3$-array. The \emph{regular colouring defect}
$\rdf(G)$ is the least number of uncovered edges of a regular
$3$-array of~$G$; if $G$ has no regular $3$-array, one puts
$\rdf(G)=|E(G)|$ \citep{KMNS26}. In either case
$\df(G)\le\rdf(G)$.

The two defects agree on every snark of colouring defect~$3$
\citep[Corollary~3.2]{KMNS26}. They also agree on every simple
triangle-free bridgeless cubic graph $G$ with $\df(G)\le5$. Indeed,
by a theorem of Steffen every $3$-array of such a graph with $\df(G)$
uncovered edges is regular \citep[Theorem~2.11]{Ste15}. The
same theorem shows that every simple bridgeless cubic graph of
colouring defect at most $6$ has a regular $3$-array. At colouring
defect $4$ the two invariants can already be far apart: for every
integer $d\ge4$ there is a bridgeless cubic graph of colouring defect
$4$ and regular colouring defect at least~$d$
\citep[Theorem~1.1]{KMNS26}. These graphs contain triangles, which
led to the following problem.

\begin{problemnn}[Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and \v{S}koviera {\citep[Problem~5.1]{KMNS26}}]
Is there a family of cyclically $4$-edge-connected snarks of girth at
least~$5$ on which the difference between the regular colouring
defect and the colouring defect is unbounded?
\end{problemnn}

A snark as in the problem is simple and triangle-free. By Steffen's
theorem its two defects can differ only if its colouring defect is at
least~$6$. Our main result shows that colouring defect $6$ suffices,
and that the cyclic edge-connectivity can be raised to~$5$. The
\emph{oddness} of a bridgeless cubic graph is the least number of odd
circuits in a $2$-factor of the graph.

\Needspace{6\baselineskip}
\begin{theorem}\label{thm:main}
Let $c\in\{4,5\}$ and let $k\ge1$ be an integer. There is a simple
snark $X$ of girth~$5$, cyclic edge-connectivity~$c$ and oddness~$2$
that has a regular $3$-array and satisfies
\[
  \df(X)=6
  \qquad\text{and}\qquad
  \rdf(X)\ge k+6 .
\]
\end{theorem}

The snarks of \Cref{thm:main} are built from a snark $H$ of large
girth. Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and
\v{S}koviera~\bothcite{KMNS22} constructed cyclically
$5$-edge-connected snarks $H$ of arbitrarily large girth that contain
two adjacent vertices $u$ and $v$ for which $H-\{u,v\}$ is
$3$-edge-colourable. We delete $u$ and $v$ and keep the four edges
that lose an end as dangling edges. In every $3$-edge-colouring of
the resulting $4$-pole the two dangling edges at the former
neighbours of $u$ receive the same colour. We take four copies of the
$4$-pole and two pentagons joined by an edge, attach these two
dangling edges of each copy to two adjacent vertices of a pentagon,
and join the remaining dangling edges of the four copies in a cyclic
fashion (\Cref{sec:construction}). The attachments force two edges at one vertex of a pentagon
to have the same colour, so the resulting graph $X_4$ has no
$3$-edge-colouring. A colouring of the $4$-pole extends to a
$3$-array of $X_4$ whose six uncovered edges, four doubly covered
edges and single triply covered edge all lie in the pentagons and on
the edge that joins them (\Cref{lem:array}). Every circuit of $X_4$
other than the two pentagons passes through a copy of the $4$-pole and
is at least as long as the girth of~$H$ (\Cref{lem:girth}). In a
regular $3$-array the edges that are
not simply covered form even circuits with alternately uncovered and
doubly covered edges. The number of uncovered edges of such an array
is therefore at least half the girth of~$H$.

The four edges that leave a copy of the $4$-pole form a cyclic edge
cut of~$X_4$. To reach cyclic edge-connectivity $5$ we delete a third
vertex $w$ of $H$, adjacent to~$v$, and use the resulting $5$-pole in
the same way. The two dangling edges at the former neighbours of $u$
again receive equal colours in every colouring, provided that
$H-\{v,w\}$ has no $3$-edge-colouring. We find an edge $vw$ with this
property next to an edge $uv$ as above by means of the superposition
structure of~$H$ (\Cref{lem:path}). The cyclic edge-connectivity of
both graphs is determined in \Cref{sec:cuts}.

The snarks $X_4$ and $X_5$ are not critical, and they are not
permutation snarks. For these two classes and for two related ones,
the preprint~\bothcite[-1.15cm]{U26} of this series considers whether
the two defects always agree. We state the conjecture that they do in
\Cref{sec:classes}, where we also show that our snarks lie outside
all four classes.

\pagebreak
\section{Two multipoles from a snark of large girth}\label{sec:poles}

Let $G$ be a cubic graph and let $R$ be a set of vertices of~$G$.
Delete $R$ and keep every edge with exactly one end in $R$ as a
\emph{dangling edge}, incident only with its end outside~$R$. The
result is a \emph{multipole}, and a \emph{$k$-pole} if it has $k$
dangling edges. The vertex of a dangling edge is its \emph{terminal}.
A \emph{$3$-edge-colouring} of a multipole assigns one of three
colours to every edge, dangling edges included, so that the three
edges at each vertex receive distinct colours. Every
$3$-edge-colouring of the graph $G-R$ extends to the multipole,
because the dangling edges at a vertex can take the colours missing
there. To \emph{attach} a dangling edge to a vertex means to make
this vertex its second end. To \emph{join} two dangling edges means
to replace them by one edge between their terminals.

We use the nonzero elements of $\mathbb{Z}_2\times\mathbb{Z}_2$ as
colours and call them $1$, $2$ and~$3$. Three colours are pairwise
distinct if and only if their sum is zero. Adding these equations
over all vertices of a multipole gives the Parity Lemma
\citep[Lemma~2.1]{KMNS26}: in every $3$-edge-colouring of a multipole
the colours of the dangling edges sum to zero.

Throughout the paper $h\ge14$ is an even integer, and $H$ is a snark
of girth $h$ constructed in \citep[proof of Theorem~5.1]{KMNS22}; the
construction is also described after \citep[Theorem~4.3]{KMNS26}. We
need three of its properties. First,
$H$ is cyclically $5$-edge-connected. Secondly, $H$ has two adjacent
vertices $u_0$ and $v_0$ such that $H-\{u_0,v_0\}$ is
$3$-edge-colourable. Thirdly, $H$ arises from the Petersen graph $P$
by a superposition, which we now recall.

In that construction $L$ is a connected vertex-transitive bipartite
cubic graph of girth~$h$, chosen as in \citep[proof of Theorem~5.1]{KMNS22}.
The attachments in the superposition are those of that proof, so that
$H-\{u_0,v_0\}$ is $3$-edge-colourable. Let
$Y$ be the $5$-pole obtained from $L$ by deleting the three vertices
of a path. The second ingredient is a $6$-pole~$F$, built
in~\citep{KMNS22} from three copies of the Petersen graph and four
copies of~$Y$, whose dangling edges are divided into two triples. In every
$3$-edge-colouring of $F$ the colours of the first triple have a
nonzero sum. By the Parity Lemma the colours of the second triple
have the same sum, which is called the \emph{total flow} through~$F$.
Let $t_0t_1t_2t_3t_4t_5$ be a circuit of length $6$ in~$P$. In $H$
the four edges $t_1t_2$, $t_2t_3$, $t_4t_5$ and $t_5t_0$ are replaced
by copies of~$F$, with one triple at each end of the edge, and the
four vertices $t_0$, $t_1$, $t_3$ and $t_4$ are replaced by copies
of~$Y$. At each of these four vertices the triple of the adjacent
copy of $F$ is joined with three dangling edges of the copy of~$Y$,
and the other two dangling edges of this copy of $Y$ take the place
of the two edges of $P$ at the vertex that are not replaced. At $t_2$
and at $t_5$ two copies of $F$ meet. One dangling edge from each of
the two triples is attached to the vertex, and the remaining two
dangling edges of one triple are joined with those of the other.

\begin{lemma}\label{lem:Q}
Let $Y^0$ be one of the four copies of $Y$ in $H$ that replace
vertices of~$P$. Then the $5$-pole $H-V(Y^0)$ has no
$3$-edge-colouring.
\end{lemma}

\begin{proof}
We adapt the argument of \citep[proof of Theorem~5.1]{KMNS22} which
shows that $H$ is a snark. Let $t$ be the vertex of $P$ replaced
by~$Y^0$, and suppose that $\xi$ is a $3$-edge-colouring of the
$5$-pole $Q=H-V(Y^0)$. Each copy of $F$ lies in $Q$ together with its
six dangling edges, and every edge of $P$ that is not replaced is an
edge of~$Q$, possibly a dangling one. For an edge $e$ of $P$ let
$\xi^*(e)$ be the total flow of $\xi$ through the copy of $F$ that
replaces~$e$, and let $\xi^*(e)=\xi(e)$ if $e$ is not replaced. All
values of $\xi^*$ are nonzero.

Let $s\ne t$ be a vertex of~$P$. We claim that the values of $\xi^*$
on the three edges of $P$ at $s$ sum to zero. If $s$ is replaced by a
copy of~$Y$, this is the Parity Lemma for that copy: three of its
dangling edges are the edges of a triple of a copy of~$F$, and the
other two are edges of $P$ that are not replaced. If $s$ is $t_2$
or~$t_5$, then
each of the two edges that join the two triples at $s$ contributes
its colour to both total flows. Hence the two total flows sum to the
sum of the colours of the two dangling edges attached to~$s$, and
with the colour of the third edge at $s$ the sum is zero. At every
other vertex $s$ the values of $\xi^*$ are the colours of the three
edges of $H$ at~$s$.

Now add these nine equations. Every edge of $P$ that is not incident
with $t$ occurs in two of them, and each of the three edges at $t$
occurs in one. Hence the three values of $\xi^*$ at $t$ sum to zero
as well. Thus $\xi^*$ is a $3$-edge-colouring of the Petersen graph,
which is impossible.
\end{proof}

\begin{lemma}\label{lem:path}
The snark $H$ contains a path $uvw$ such that $H-\{u,v\}$ is
$3$-edge-colourable and $H-\{v,w\}$ is not.
\end{lemma}

\begin{proof}
Let $Y^0$ be as in \Cref{lem:Q}. The terminals of $Y^0$ are the
neighbours in $L$ of the deleted path, and any two neighbours of this
path are joined in $L$ by a path of length at most $4$ whose inner
vertices are deleted. Since $L$ has girth $h>6$, there are five
distinct terminals, each of them has two neighbours in~$Y^0$, and no
two of them are adjacent or have a common neighbour. Let $x$ be a
neighbour in $Y^0$ of a terminal. Then $x$ is not a terminal, and it
has a neighbour $y$ in $Y^0$ that is not a terminal either. All edges
of $H$ at $x$ and at $y$ lie in~$Y^0$. Hence the graph $H-\{x,y\}$
contains the $5$-pole $H-V(Y^0)$ together with its five dangling
edges. A $3$-edge-colouring of $H-\{x,y\}$ would restrict to one of
this $5$-pole, so there is none by \Cref{lem:Q}.

Since $H$ is connected, there is a sequence of edges of $H$ that
starts with $u_0v_0$ and ends with $xy$ and in which consecutive
edges have a common end. Deleting the two ends of the first edge
leaves a $3$-edge-colourable graph, and deleting the two ends of the
last edge does not. Therefore the sequence contains consecutive edges
$uv$ and $vw$ with the required property.
\end{proof}

We fix a path $uvw$ as in \Cref{lem:path}. Let $N_4$ be the $4$-pole
obtained from $H$ by deleting $u$ and~$v$, and let $N_5$ be the
$5$-pole obtained by deleting $u$, $v$ and~$w$. For $c\in\{4,5\}$ we
denote by $a_1$ and $a_2$ the dangling edges of $N_c$ at the two
neighbours of $u$ other than~$v$. The $4$-pole $N_4$ has two further
dangling edges $b_1$ and~$b_2$, at the two neighbours of $v$ other
than~$u$. The $5$-pole $N_5$ has three further dangling edges: $b_1$
and $b_2$ at the two neighbours of $w$ other than~$v$, and $r$ at the
third neighbour of~$v$. We write $N_c$ also for the graph $H-\{u,v\}$
or $H-\{u,v,w\}$ that underlies the multipole.

\begin{lemma}\label{lem:colourings}
Let $c\in\{4,5\}$.
\begin{enumerate}
\item The multipole $N_c$ has a $3$-edge-colouring.
\item Every $3$-edge-colouring of $N_c$ gives $a_1$ and $a_2$ the
same colour.
\end{enumerate}
\end{lemma}

\begin{proof}
A $3$-edge-colouring of $H-\{u,v\}$ extends to~$N_4$. The vertex $w$
is a terminal of~$N_4$. Deleting it turns its two edges in the graph
$N_4$ into the dangling edges $b_1$ and $b_2$ of~$N_5$, and the
dangling edge of $N_4$ at the third neighbour of $v$ is the edge $r$
of~$N_5$. Hence a colouring of $N_4$ restricts to a colouring
of~$N_5$, which proves~(i).

For (ii) suppose that a $3$-edge-colouring gives $a_1$ and $a_2$
distinct colours, with sum $\sigma\ne0$. If $c=4$, then the colours
of $b_1$ and $b_2$ also sum to $\sigma$ by the Parity Lemma. Restoring
$u$ and $v$ and colouring the edge $uv$ by $\sigma$ then yields a
$3$-edge-colouring of~$H$; this argument is from \citep[proof of
Theorem~4.2]{KMNS26}. If $c=5$, then restoring $u$ with its two edges
$a_1$ and $a_2$ yields a $3$-edge-colouring of the graph
$H-\{v,w\}$, contrary to the choice of the path~$uvw$.
\end{proof}

\begin{lemma}\label{lem:terminals}
Let $c\in\{4,5\}$. The multipole $N_c$ has $c$ distinct terminals. No
two of them are adjacent or have a common neighbour. Every terminal
has degree $2$ in the graph~$N_c$, and every other vertex has
degree~$3$. Every path in $N_c$ between two distinct terminals has
length at least $h-c+1$, and every circuit in $N_c$ has length at
least~$h$.
\end{lemma}

\begin{proof}
Any two neighbours of deleted vertices are joined in $H$ by a path of
length at most $c-1$ all of whose inner vertices are deleted. If two
of the dangling edges had the same terminal, then $H$ would contain a
circuit of length at most~$4$. Hence the terminals are distinct, and
each of them has degree $2$ in~$N_c$. A path of length $\ell$ in
$N_c$ between two distinct terminals closes to a circuit of $H$ of
length at most $\ell+c-1$, so $\ell\ge h-c+1>2$. The last assertion
holds because $N_c$ is a subgraph of~$H$.
\end{proof}

\section{The snarks \texorpdfstring{$X_4$}{X4} and \texorpdfstring{$X_5$}{X5}}\label{sec:construction}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[tbp]
\hypertarget{gp:fig:X}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,wire/.style={line width=.55pt},
  node label/.style={font=\small,inner sep=2.6pt}]
  \path[use as bounding box] (-4.9,1.2) rectangle (4.9,-4.05);
  \coordinate (v0) at (-2.61,.77);
  \coordinate (v1) at (-4.35,-.05);
  \coordinate (v2) at (-3.93,-1.01);
  \coordinate (v3) at (-1.29,-1.01);
  \coordinate (v4) at (-.87,-.05);
  \coordinate (v5) at (2.61,.77);
  \coordinate (v6) at (.87,-.05);
  \coordinate (v7) at (1.29,-1.01);
  \coordinate (v8) at (3.93,-1.01);
  \coordinate (v9) at (4.35,-.05);
  \draw[wire] (v0)--(v1)--(v2)--(v3)--(v4)--cycle;
  \draw[wire] (v5)--(v6)--(v7)--(v8)--(v9)--cycle;
  \draw[wire] (v0)--(v5);
  \foreach \i/\x in {0/-4.15,1/-1.15,2/1.15,3/4.15}{
    \draw[wire,rounded corners=2pt,fill=black!4]
      (\x-.61,-2.32) rectangle (\x+.61,-1.60);
    \node at (\x,-1.96) {$N^{\i}$};
    \coordinate (al\i) at (\x-.38,-1.60);
    \coordinate (ar\i) at (\x+.38,-1.60);
    \coordinate (bl\i) at (\x-.38,-2.32);
    \coordinate (br\i) at (\x+.38,-2.32);
    \coordinate (wl\i) at (\x-.61,-1.96);
    \coordinate (wr\i) at (\x+.61,-1.96);
  }
  \foreach \i/\p in {1/al0,2/ar0,3/al1,4/ar1,6/al2,7/ar2,8/al3,9/ar3}
    \draw[wire] (v\i)--(\p);
  \draw[wire] (bl0) .. controls +(0,-2.20) and +(0,-2.20) .. (br3);
  \draw[wire] (br0) .. controls +(0,-1.27) and +(0,-1.27) .. (br2);
  \draw[wire] (br1) .. controls +(0,-.52) and +(0,-.52) .. (bl2);
  \draw[wire,preaction={draw=white,line width=2.9pt}]
    (bl1) .. controls +(0,-1.27) and +(0,-1.27) .. (bl3);
  \draw[wire,densely dashed] (wr0)--(wl1);
  \draw[wire,densely dashed] (wr2)--(wl3);
  \foreach \i/\pos in {0/above,1/left,2/above right,3/above left,4/right,
                      5/above,6/left,7/above right,8/above left,9/right}{
    \fill (v\i) circle (1.25pt);
    \node[node label,\pos] at (v\i) {$\i$};
  }
\end{tikzpicture}
\caption{The graphs $X_4$ and $X_5$. Each box is a copy of the multipole $N_c$. The solid curves below the boxes are the joins of step~(ii); each of them joins two copies of $b_1$ or two copies of~$b_2$. The two dashed joins are present only in~$X_5$.}
\end{figure}
\endgroup
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:X}{}\fi

Fix $c\in\{4,5\}$. By \Cref{lem:colourings} and a permutation of the
colours there is a $3$-edge-colouring $\varphi$ of $N_c$ with
$\varphi(a_1)=\varphi(a_2)=3$, and we fix such a colouring.

Let $D$ be the graph with vertices $0,1,\dots,9$ whose edges are
those of the two pentagons $01234$ and $56789$ and the edge joining
$0$ and~$5$. We write $ij$ for the edge of $D$ joining $i$ and~$j$.
Take four copies $N^0,N^1,N^2,N^3$ of~$N_c$, disjoint from one
another and from~$D$, and mark the copy in $N^i$ of an edge of $N_c$
by the superscript~$i$. The graph $X_c$ is obtained in three steps.
\begin{enumerate}
\item Attach $a_1^0,a_2^0$ to $1,2$, attach $a_1^1,a_2^1$ to $3,4$,
attach $a_1^2,a_2^2$ to $6,7$, and attach $a_1^3,a_2^3$ to $8,9$.
\item Join $b_1^0$ with $b_1^2$, join $b_2^2$ with $b_2^1$, join
$b_1^1$ with $b_1^3$, and join $b_2^3$ with $b_2^0$.
\item If $c=5$, join $r^0$ with $r^1$ and join $r^2$ with $r^3$.
\end{enumerate}
We call the eight edges that arise in step~(i) \emph{attachments} and
the edges that arise in steps (ii) and~(iii) \emph{joins}; see
Figure~\hyperlink{gp:fig:X}{1}.

The graph $X_c$ is cubic and has $4|V(H)|+18-4c$ vertices. Exactly
$c$ edges of $X_c$ leave each copy~$N^i$, one at each of its
terminals. Their ends outside $N^i$ are $c$ distinct vertices: two
adjacent vertices of~$D$, and terminals of $c-2$ different copies.
In particular $X_c$ is a simple graph.

\section{A \texorpdfstring{$3$}{3}-array and the circuits of \texorpdfstring{$X_c$}{Xc}}\label{sec:defects}

\begin{lemma}\label{lem:array}
The graph $X_c$ has no $3$-edge-colouring. It has a $3$-array
$(M_1,M_2,M_3)$ with exactly six uncovered edges such that the
complement of $M_3$ is a $2$-factor with exactly two odd circuits.
\end{lemma}

\begin{proof}
Suppose that $\xi$ is a $3$-edge-colouring of~$X_c$. It restricts to
$3$-edge-colourings of the multipoles $N^0$ and~$N^1$, whose dangling
edges are the edges of $X_c$ leaving them. By
\Cref{lem:colourings}(ii) the attachments at the vertices $1$ and $2$
have the same colour. At each of these two vertices the third colour, the one
different from this colour and from $\xi(12)$, is taken by the
remaining edge, so $\xi(01)=\xi(23)$. The attachments at the vertices
$3$ and $4$ give $\xi(23)=\xi(40)$ in the same way. Then two edges at the
vertex $0$ have the same colour, a contradiction.

For the $3$-array we label every edge of $X_c$ by a subset of
$\{1,2,3\}$. An edge of $N^i$ and an attachment or join that arises
from a dangling edge of $N^i$ receive the label $\{\varphi(e)\}$,
where $e$ is the corresponding edge of~$N_c$. This is well defined
for the joins, because each join arises from the copies of one
dangling edge of $N_c$ in two of the four copies. Every attachment
has label~$\{3\}$. The edges of $D$ are labelled as follows:
\[
\begin{array}{c|l}
\text{label} & \text{edges of $D$}\\ \hline
\{1,2,3\} & 05\\
\{1,2\}   & 12,\ 34,\ 67,\ 89\\
\varnothing & 01,\ 04,\ 23,\ 56,\ 59,\ 78 .
\end{array}
\]
The three labels at a vertex of a copy $N^i$ are the three singletons.
The labels at the vertices $0$ and $5$ are $\varnothing$,
$\varnothing$ and $\{1,2,3\}$, and the labels at each of the other
eight vertices of $D$ are $\varnothing$, $\{1,2\}$ and~$\{3\}$. Thus
the labels at every vertex of $X_c$ partition $\{1,2,3\}$, and for
$j\in\{1,2,3\}$ the edges whose label contains $j$ form a perfect
matching~$M_j$. The uncovered edges of $(M_1,M_2,M_3)$ are the six
edges with the empty label.

The complement of $M_3$ is a $2$-factor. It contains all edges of the
two pentagons, which are therefore two of its circuits. Every other
edge of the $2$-factor has label $\{1\}$ or~$\{2\}$, and two such
edges with a common vertex have different labels. Hence all its other
circuits are even.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}\label{lem:girth}
Every circuit of $X_c$ other than the two pentagons has length at
least $h+4-c$. In particular $X_c$ has girth~$5$, and each of its
even circuits has length at least~$h$.
\end{lemma}

\begin{proof}
Let $C$ be a circuit of~$X_c$. If $C$ lies in a copy~$N^i$, then its
length is at least~$h$ by \Cref{lem:terminals}. If $C$ meets no copy,
then it lies in~$D$ and is one of the two pentagons. In the remaining
case $C$ meets a copy $N^i$ and leaves it. Let $T$ be a maximal
subpath of $C$ in~$N^i$. Its two ends are terminals, and the two
edges of $C$ that follow $T$ at its ends leave~$N^i$. Only one edge
leaves $N^i$ at each terminal, so the ends of $T$ are distinct, and
$T$ has length at least $h-c+1$ by \Cref{lem:terminals}. The two
edges of $C$ leaving $N^i$ have distinct ends outside~$N^i$, so $C$
contains at least one further edge. Thus $C$ has length at least
$(h-c+1)+2+1=h+4-c$. Since $h$ is even and $h+4-c\ge h-1$, every even
circuit of $X_c$ has length at least~$h$.
\end{proof}

\section{Cyclic edge-connectivity}\label{sec:cuts}

We use the following count repeatedly. Let $W$ be a set of $n$
vertices of degree $3$ in a graph~$G$. If $W$ induces a forest with
$m$ components, then
\begin{equation}\label{eq:forest}
  |\delta_G(W)|=3n-2(n-m)=n+2m .
\end{equation}
The first lemma controls the cuts inside a copy of~$N_c$.

\begin{lemma}\label{lem:local}
Let $c\in\{4,5\}$ and let $U$ be a nonempty proper subset of
$V(N_c)$.
\begin{enumerate}
\item If $|\delta_H(U)|\le4$, then $U$ induces a forest.
\item If at most two edges of $N_c$ join $U$ to $V(N_c)\setminus U$,
then exactly two do, and one of the sets $U$ and
$V(N_c)\setminus U$ consists of a single terminal.
\end{enumerate}
In particular the graph $N_c$ is connected.
\end{lemma}

\begin{proof}
For (i) let $W=V(H)\setminus U$. This set contains the $c-2$ deleted
vertices and a vertex of~$N_c$, so it has at least three vertices. If
$W$ induced a forest, then $|\delta_H(W)|\ge5$ by~\eqref{eq:forest}.
Hence $H[W]$ contains a circuit. Since $H$ is cyclically
$5$-edge-connected and $|\delta_H(U)|\le4$, the graph $H[U]$ contains
no circuit.

For (ii) we may assume that $U$ contains at most two of the $c\le5$
terminals; otherwise we exchange $U$ and its complement in~$N_c$. The
edges of $\delta_H(U)$ are the edges of $N_c$ that leave $U$ and one
edge at each terminal in~$U$. Hence $|\delta_H(U)|\le4$, and by (i)
and~\eqref{eq:forest} the set $U$ induces a forest with $n$ vertices
and $m$ components, where $n+2m\le4$. So $U$ is a single vertex or a
pair of adjacent vertices. Two adjacent vertices are not both
terminals, so by \Cref{lem:terminals} their degrees in $N_c$ sum to
at least~$5$, and at least three edges of $N_c$ leave the pair. Hence
$U=\{x\}$ for a vertex $x$ of degree at most $2$ in~$N_c$. By
\Cref{lem:terminals} the vertex $x$ is a terminal, and exactly two
edges of $N_c$ leave it.
\end{proof}

Let $S_c$ be the graph obtained from $X_c$ by contracting each copy
$N^i$ to a single vertex~$p_i$. Its vertices are $0,1,\dots,9$ and
$p_0,p_1,p_2,p_3$. Its edges are those of~$D$, the eight attachments,
which join $p_0$ to $1$ and~$2$, $p_1$ to $3$ and~$4$, $p_2$ to $6$
and~$7$, and $p_3$ to $8$ and~$9$, and the joins. The joins of
step~(ii) form the circuit $p_0p_2p_1p_3$, and for $c=5$ the joins of
step~(iii) are the edges $p_0p_1$ and~$p_2p_3$. Thus $p_i$ has degree
$c$ in~$S_c$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:skeleton}
Let $c\in\{4,5\}$.
\begin{enumerate}
\item If an edge cut of $S_c$ has at most $c-1$ edges, then one of
its shores contains $p_0,p_1,p_2,p_3$ and the other shore induces a
forest.
\item For each $i$ the graph $S_c-p_i$ is connected and has no
bridge.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider an edge cut of $S_c$ with at most $c-1$ edges and suppose
that both shores contain some~$p_i$. The joins form a circuit of
length $4$ if $c=4$ and a complete graph on four vertices if $c=5$,
so the cut contains at least two joins in the first case and at least
three in the second. In either case at most one edge of the cut is
not a join. A pentagon meeting both shores has at least two edges in the
cut. Hence each pentagon lies in one shore. The two attachments at
$p_i$ lead to the same pentagon, so the cut contains both or neither
of them, and therefore neither. Thus $p_0$ and $p_1$ lie in the shore
of the pentagon $01234$, and $p_2$ and $p_3$ lie in the shore of the
other pentagon. These shores are different by our assumption. Then
the cut contains the four joins $p_0p_2$, $p_2p_1$, $p_1p_3$,
$p_3p_0$ and the edge~$05$, which is impossible.

Hence one shore contains all~$p_i$, and the other shore $Z$ consists
of vertices of~$D$. Suppose that $Z$ contains a pentagon, say
$01234$. Then the cut contains the four attachments at this pentagon.
It also contains the edge~$05$, or else $5\in Z$; in the latter case
it contains the four attachments at the pentagon $56789$ or at least
two edges of this pentagon. In each case the cut has at least five
edges. So $Z$ contains no pentagon. Every circuit of $D$ is a
pentagon, and (i) follows.

For (ii) suppose that the vertices of $S_c-p_i$ are partitioned into
two nonempty sets with at most one edge of $S_c-p_i$ between them.
At most two of the $c\le5$ edges at $p_i$ lead to one of the two
sets, say to~$Z$. Then $\delta_{S_c}(Z)$ is an edge cut of $S_c$ with
at most three edges, and $3\le c-1$. The shore $Z$ does not
contain~$p_i$, so by (i) it induces a forest of vertices of~$D$, with
$n$ vertices and $m\ge1$ components. By~\eqref{eq:forest} the cut has
$n+2m$ edges. At most $n$ of them are incident with~$p_i$, since each
vertex of $D$ is incident with at most one attachment. So at least
$2m\ge2$ edges of the cut belong to $S_c-p_i$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:cuts}
Let $c\in\{4,5\}$. The graph $X_c$ is connected and bridgeless, and
its cyclic edge-connectivity is~$c$.
\end{proposition}

\begin{proof}
The copies $N^i$ are connected by \Cref{lem:local}, and $S_c$ is
connected. Hence $X_c$ is connected.

Suppose that $X_c$ has a cyclic edge cut with at most $c-1$ edges,
and choose one with the least number of edges. We say that the cut
\emph{splits} a copy $N^i$ if both shores contain vertices of~$N^i$.
By \Cref{lem:local}(ii) the cut then contains at least two edges
of~$N^i$.

Suppose first that the cut contains exactly two edges of some
copy~$N^i$. By \Cref{lem:local}(ii) one shore contains a single
vertex $x$ of~$N^i$, a terminal, and the other shore contains the two
neighbours of $x$ in~$N^i$. Move $x$ to the other shore. Two edges
at $x$ leave the cut and at most one edge enters it. In its old shore
$x$ had at most one neighbour, so it lay on no circuit there, and
both new shores still contain circuits. This contradicts the choice
of the cut.

Suppose next that the cut splits no copy. Then its shores are unions
of copies and vertices of~$D$, and it corresponds to an edge cut of
$S_c$ with the same number of edges. By \Cref{lem:skeleton}(i) one
shore contains no copy and induces a forest in~$D$. This shore
contains no circuit, a contradiction.

In the remaining case the cut contains at least three edges of some
copy~$N^i$. At most $c-4\le1$ of its edges lie outside~$N^i$, so the
cut splits no other copy. If both shores contained vertices
outside~$N^i$, then contracting the other three copies would give a
partition of the vertices of $S_c-p_i$ into two nonempty sets with at
most one edge between them, contrary to \Cref{lem:skeleton}(ii).
Hence one shore contains all vertices outside~$N^i$, and the other
shore $U$ is a nonempty proper subset of~$V(N^i)$. The cut consists
of the edges of $N^i$ that leave $U$ and of the edges that leave
$N^i$ at the terminals in~$U$. If we identify $N^i$ with~$N_c$, this
gives $|\delta_H(U)|\le c-1\le4$. By \Cref{lem:local}(i) the shore
$U$ induces a forest, a contradiction.

Thus every cyclic edge cut of $X_c$ has at least $c$ edges. A bridge
of $X_c$ would be an edge cut with connected shores. Neither shore
induces a tree by~\eqref{eq:forest}, so the cut would be cyclic.
Hence $X_c$ is bridgeless. Finally, $X_c$ has a cyclic edge cut with
$c$ edges. For $c=4$ take the four edges that leave~$N^0$; the graph
$N^0$ contains a circuit because its minimum degree is~$2$, and the
other shore contains the pentagons. For $c=5$ take the five edges
that leave the pentagon $01234$, namely its four attachments and the
edge~$05$; the other shore contains the pentagon $56789$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $h=2k+12$ and $X=X_c$. By \Cref{lem:array} and \Cref{prop:cuts}
the graph $X$ is a snark of cyclic edge-connectivity~$c$. It is
simple by construction and has girth $5$ by \Cref{lem:girth}. Its oddness is at
most~$2$ by \Cref{lem:array}. The oddness of a cubic graph is even,
because the graph has an even number of vertices, and it is zero only
if the graph has a $3$-edge-colouring. Hence $X$ has oddness~$2$.

By \Cref{lem:array} we have $\df(X)\le6$. Since $X$ is simple and
bridgeless, it has a regular $3$-array
\citep[Theorem~2.11]{Ste15}. Consider any regular $3$-array of~$X$.
Its edges that are not simply covered form pairwise disjoint even
circuits in which uncovered and doubly covered edges alternate
\citep[Proposition~3.1]{KMNS26}. At least one such circuit exists,
since $X$ has no $3$-edge-colouring. By \Cref{lem:girth} it has
length at least~$h$, and half of its edges are uncovered. Therefore
\[
  \rdf(X)\ge \frac h2=k+6\ge7 .
\]
Finally suppose that $\df(X)\le5$. As $X$ is also triangle-free,
every $3$-array of $X$ with $\df(X)$ uncovered edges is regular
\citep[Theorem~2.11]{Ste15}. This gives $\rdf(X)\le5$, a
contradiction. Hence $\df(X)=6$.
\end{proof}

\section{Critical snarks and permutation snarks}\label{sec:classes}

A snark $G$ is \emph{critical} if $G-\{x,y\}$ is $3$-edge-colourable
for every pair of adjacent vertices $x$ and~$y$, and \emph{bicritical}
if this holds for every pair of distinct vertices. A graph is
\emph{hypohamiltonian} if it has no Hamiltonian circuit while each of
its vertex-deleted subgraphs has one. A \emph{permutation snark} is a
snark with a $2$-factor that consists of two induced circuits. Every
bicritical snark is critical. The snarks of \Cref{thm:main} belong to
none of these four classes.

\begin{proposition}\label{prop:classes}
Let $c\in\{4,5\}$. The snark $X_c$ is neither critical nor
hypohamiltonian, and it is not a permutation snark.
\end{proposition}

\begin{proof}
By \Cref{lem:terminals} a vertex of $N^3$ has at most one terminal
among its neighbours. Hence a vertex $x$ of $N^3$ that is not a
terminal has a neighbour $y$ in $N^3$ that is not a terminal either.
All edges of $X_c$ at $x$ and at $y$
lie in~$N^3$, so the graph $X_c-\{x,y\}$ contains the pentagon
$01234$ and the copies $N^0$ and $N^1$ with all edges that leave
them. The first part of the proof of \Cref{lem:array} applies to this
graph and shows that it has no $3$-edge-colouring. Hence $X_c$ is not
critical. Suppose that $X_c-x$ has a Hamiltonian circuit. Deleting
$y$ from the circuit leaves a path through all vertices of
$X_c-\{x,y\}$. Colour its edges alternately $1$ and~$2$, and colour
all other edges of $X_c-\{x,y\}$ by~$3$. An inner vertex of the path
is incident with two edges of the path and with at most one other
edge. Each end of the path is a neighbour of~$y$, so it has degree at
most $2$ in $X_c-\{x,y\}$ and is likewise incident with at most one
edge outside the path. This is a $3$-edge-colouring of
$X_c-\{x,y\}$, a contradiction. Hence $X_c$ is not hypohamiltonian.

Now suppose that $X_c$ has a $2$-factor that consists of two induced
circuits $C_1$ and~$C_2$, and let $M$ be the complementary perfect
matching. Every edge of $M$ joins $C_1$ to~$C_2$, so $M$ is the edge
cut $\delta_{X_c}(V(C_1))$ and both circuits have length
$|V(X_c)|/2=2|V(H)|+9-2c$. This number exceeds $|V(N_c)|+2$. In
particular neither circuit lies in the copy~$N^0$. Hence the edges of
$C_1$ and $C_2$ with an end in $N^0$ form pairwise disjoint paths,
each of which begins and ends with an edge that leaves~$N^0$, and
these paths cover all vertices of~$N^0$. Colour the edges of each
path alternately $1$ and~$2$, and colour the remaining edges of $N^0$
and the remaining edges leaving $N^0$ by~$3$; they belong to~$M$.
This is a $3$-edge-colouring of the multipole~$N^0$, and the colours
$1$ and $2$ may be exchanged on each path separately. By
\Cref{lem:colourings}(ii) the attachments at the vertices $1$ and $2$
receive the same colour in all these colourings. So either both attachments
belong to~$M$, or they are the first and the last edge of the same
path.

In the first case the edges $01$, $12$ and $23$ lie on the two
circuits, and at most one of the edges $34$ and $40$ belongs to~$M$.
An edge cut contains an even number of edges of each circuit, so $M$
contains no edge of the pentagon $01234$. Then this pentagon is one
of the circuits $C_1$ and~$C_2$, which is impossible because of their
length. In the second
case some $C_j$ contains a path from the vertex $1$ to the vertex $2$
whose inner vertices lie in~$N^0$. Since $C_j$ is an induced circuit, it contains the
edge~$12$ and therefore consists of this path and the edge~$12$. Its
length is then at most $|V(N_c)|+2$, again a contradiction.
\end{proof}

In~\citep{U26} the term \emph{snark} is restricted to cyclically
$4$-edge-connected graphs of girth at least~$5$. We make this restriction
explicit in the following conjecture. By \Cref{prop:classes} the snarks
of \Cref{thm:main} lie outside its scope.

\begin{conjecturenn}[Equality of the two defects {\citep{U26}}]
Every cyclically $4$-edge-connected snark $G$ of girth at least~$5$
that is critical, bicritical, hypohamiltonian or a permutation snark
has a regular $3$-array with $\df(G)$ uncovered edges. In other
words,
\[
  \df(G)=\rdf(G).
\]
\end{conjecturenn}

As observed in~\citep{U26}, Steffen's theorem
\citep[Theorem~2.11]{Ste15} confirms the conjecture for the snarks of
colouring defect at most $5$ in these classes. A counterexample would
therefore have colouring defect at least~$6$, the value attained by
the snarks of \Cref{thm:main}.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}